\documentclass[11pt,a4paper]{article}
\usepackage[margin=26mm,top=23mm,bottom=23mm,headheight=14pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs,tabularx,xcolor,tikz}
\usetikzlibrary{arrows.meta,calc,positioning}
\definecolor{sea}{HTML}{006760}
\definecolor{ink}{HTML}{193A62}
\definecolor{copper}{HTML}{AF441F}
\usepackage[colorlinks,linkcolor=ink,citecolor=sea,urlcolor=sea,pdfauthor={Eren Ercan},bookmarksnumbered]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{question}[theorem]{Question}
\newcommand{\C}{\mathbb C}

\newcommand{\link}[2]{\hyperref[#1]{#2~\ref*{#1}}}
\newcommand{\opening}[2]{\hypersetup{pdftitle={#1},pdfsubject={#2}}
\begin{center}\vspace*{-1mm}{\LARGE\bfseries #1\par}\vspace{3mm}
{\large Eren Ercan}\quad\href{mailto:eren321@gmail.com}{\texttt{eren321@gmail.com}}\end{center}}
\newcommand{\resulthead}{\par\medskip\noindent{\large\bfseries Results}\par\smallskip}
\newcolumntype{Y}{>{\raggedright\arraybackslash}X}
\newcolumntype{L}[1]{>{\raggedright\arraybackslash}p{#1}}
\newcommand{\rowhead}{\toprule\textbf{Hypothesis}&\textbf{Conclusion}&\textbf{Proof}\\\midrule}

\newcommand{\Mat}{\operatorname{Mat}}
\begin{document}
\opening{Growth exponents of finitely presented nil algebras}{Gelfand--Kirillov dimension two, all square matrices and the full spectrum of growth exponents}
\begin{abstract}
We construct an infinite-dimensional finitely presented quadratic algebra of Gelfand--Kirillov dimension two in which every square matrix is nilpotent. The same signed word relations work over every field and matrix nilpotence persists under arbitrary commutative scalar extension. More generally the possible lower and upper growth exponents, allowing infinity, are precisely the lower and upper limits of computable rational sequences in $[2,\infty)$. Growth in each degree has the same exponents shifted down by one. Both conclusions persist in every infinite-dimensional quotient, using its word filtration. For arbitrary infinite homogeneous algebras generated in degree one the only additional cumulative pair is $(1,1)$. Testing dimension two is $\Pi^0_3$-complete even on the infinite matrix examples. The construction compares two copies of a string inside a long interval. Local equations can erase the pair, while a cut separating the copies retains the string. Almost every cut gives a large Schmidt rank in each nonzero open-chain state. Separated cuts give multiplicative bounds.
\end{abstract}
\tableofcontents

\section{The spectrum}
Write $A$ for the positive algebra generated by letters of degree one, $h(n)=\dim A_n$, $H(n)=1+\sum_{j=1}^n h(j)$, and
\[
 u(n)=\sqrt{\log n\,\log\log n}.
\]
An exponent pair of a positive function $f$ means the lower and upper limits of $\log f(n)/\log n$. For $H$ the upper endpoint is the Gelfand--Kirillov dimension. A word is positive if it has positive length.

\begin{theorem}\label{main}
For infinite-dimensional algebras given by finitely many homogeneous relations on finitely many letters of degree one, in which each positive word is nilpotent, the finite exponent pairs of $H$ are exactly
\[
 \left(\liminf_j s_j,\limsup_j s_j\right),\qquad
 (s_j)\text{ a bounded computable sequence of rationals at least two}.
\]
The finite pairs for $h$ are precisely the same set shifted down by one in each coordinate. Each pair is realized with both conclusions together by a single finite list
\[
                 ab=0,\qquad ab=cd,\qquad ab=-cd
\]
over every field $k$. Every element of $\Mat_d(A\otimes_k R)$ is nilpotent for every $d$ and every commutative $k$-algebra $R$.
\end{theorem}

\begin{theorem}\label{rate}
For rational $s\ge2$ and $c>0$ the realization can be taken to satisfy, for all sufficiently large $n$,
\[
            n^{s-1}\exp(cu(n))\ \le h(n)\le\
            n^{s-1}\exp(Cu(n))
\]
for some $C$. Finiteness is recursively enumerable complete even with this alternative to finite dimension and the matrix conclusion of \link{main}{Theorem}. In the infinite cases every nonzero vector of the dual open-chain space has Schmidt rank at least $n^{(s-2)/2}\exp(cu(n))$ at a cut in the middle third. Theorem~\ref{almost} gives this bound at a proportion tending to one of all cuts.
\end{theorem}

\noindent
The case $s=2$ gives the minimum possible dimension. In fact \cite[Theorems 9 and 10]{Linear} give $h(n)=\Omega(n\sqrt{\log^* n})$ in the general setting and $\Omega(n\log n/\log\log n)$ for the signed presentations. In particular $H(n)/n^2\to\infty$. These bounds prove the lower endpoints for necessity. For the computability assertion, the finitely many coefficients belong to a finitely generated subfield. Fix generators and a finite generating set for their polynomial relations over the prime field. Ideal membership gives arithmetic and equality tests in this field. Linear algebra in each degree computes $h$ and $H$. Rational approximations to the log ratios with error tending to zero, clipped at the lower endpoint, suffice. This is an existence assertion about an algorithm for each algebra.

Zheng \cite{Zheng} attains dimension two for finitely generated nil algebras over arbitrary fields with all matrices nil over field extensions. That construction also admits a prime graded just infinite choice. The upper bound there allows an arbitrarily slowly divergent factor above quadratic growth. Here the number of defining relations is finite, a restriction which forces a specific divergence rate from below. Zelmanov's Problem~1 \cite{Zel} asks for an infinite-dimensional quadratic nil algebra. The presentation in \cite{Nil} already gives one of polynomial growth. The periodic group construction in \cite{Open} uses a finitely presented nil algebra over $\mathbb F_2$. The unsigned construction of \cite{Near} reaches dimension two for semigroups with zero squares. The distinction matters already in characteristic zero, where unsigned identifications permit the sum of the letters to have all powers nonzero. We use the simulation of \cite{Nil} and the matrix sum of \cite{Products}. The new issue is the cost of a partially visible interval. Writing the full position on a letter would spend the whole growth allowance a second time.

\resulthead
{\small\noindent\begin{tabularx}{\linewidth}{@{}L{.29\linewidth}YL{.16\linewidth}@{}}
\rowhead
One long block & Positions at intermediate moduli and independent comparisons & \link{ruler}{Lemma}\\
Complete tiles & Projection, signed lifting and matrix nilpotence & \link{lift}{Lemma}, \link{nil}{Prop.}\\
Two exposed ends & The coefficient of every scale in the growth estimate & \link{upper}{Prop.}\\
Splicing words & Independent two-sided products & \link{splice}{Thm.}\\
Infinite quotients & Persistence of both growth estimates & \link{quotient}{Thm.}\\
Separated cuts & Simultaneous Schmidt rank bounds & \link{almost}{Thm.}\\
All open chains & Full exponent lists and the decision at dimension two & \link{all}{Cor.}, \link{decision}{Cor.}\\
Adjoint operators & The same exponents for finitely presented Lie algebras & \link{lie}{Cor.}\\
\bottomrule\end{tabularx}}

\section{Positions and comparison of strings}\label{positions}
All logarithms in estimates can use any one fixed base. Fix $\ell=2$ or $3$. At level $i\ge0$ take
\[
 t=t_i=t_0D^i,\quad w=w_i=t\log_2 t,\quad B=B_i=\ell^w,\quad
 K=K_i=B^t,\qquad P_i=\prod_{j<i} K_j.
\]
Here $D,t_0$ are large powers of two. A block of $K$ sites represents a letter of the next level. Choose bounded nonnegative numbers $\lambda_i$ with $a_i=\lfloor w_i\lambda_i\rfloor$ computable in polynomial time in $t_i$ and space $O(w_i)$, with specified bounds. A fixed integer $A_*>0$ determines extra storage. All constants in the construction are fixed before $t_0$ is chosen. We will need
\begin{equation}\label{scale}
   P_i\le n<P_{i+1}\quad\Longrightarrow\quad
   \sum_{j\le i}w_j=O(w_i),\qquad w_i\asymp u(n)
\end{equation}
for large $n$. Indeed $\log P_i\asymp t_{i-1}^2\log t_{i-1}$, with fixed ratio of successive $t$'s.

A presentation consists of adjacent bans and signed changes of adjacent letters, available in both directions. A one-site test uses either incident pair. A word is live if its class is nonzero. Thus a path to a ban kills a word, and a closed path of sign $-1$ does so when the characteristic differs from two. The live components, with one representative each, give a basis by the elementary description of the linear span of edge differences. An independent track means that its rules keep the other fields fixed and do not inspect them except for the stated position tests.

\subsection*{The positions}
A block consists of the following sites, in order.
\begin{itemize}
\item There are $W=C_0 w$ indexed sites $C(1),\ldots,C(W)$ forming a work window.
\item A first sentinel, internal positions and a last sentinel form an interval indexed by $R,R+1,\ldots,K$, where $R=W+t+2<B/4$. The sentinels are distinct and have grade $t$. At an internal position $j$ store only
\[
        g=\nu_B(j)=\max\{d:B^d\mid j\},\qquad
        v=\lfloor j/B^g\rfloor\bmod B\in\{1,\ldots,B-1\}.
\]
\item A nonempty palette of colours in $\{1,\ldots,t\}$ ends at a stop $S$. Its length will be forced to be $t$ when complete. The next block starts at $C(1)$.
\end{itemize}
These lengths add to $K$. Ban all other successive types, allowing any internal grades and digits at first. We describe how to force the indicated long interval without storing $j$.

For $0\le d<t$, call a site of grade at least $d$ an anchor for this test. Its value is $v$ at grade $d$ and zero at higher grade, with the sole exception that the first sentinel has value $R$ for $d=0$. In the sequence of anchors the value must increase by one modulo $B$. Test adjacent anchors directly. For each $d$ separately put a head in each nonempty gap of nonanchors. On that gap the permitted roles form
\[
                              L^* H R^* .
\]
Here $R$ as a role denotes the right side of a head. The pair rules allow $LL,LH,HR,RR$ and exclude $R$ just after an anchor and $L$ just before one. The head slides by $HR\leftrightarrow LH$ with its state. At the left endpoint it can load any bit of the value plus one modulo $B$, with its index, and at the right endpoint the corresponding bit of the value. It may unload by the inverse move. Ban a loaded bit disagreeing at contact with either endpoint. Use the same fixed-width binary representation throughout. These rules have positive sign.

\begin{lemma}\label{ruler}
Every live complete interval between the two sentinels has the stated positions. In a piece of the interval with just one sentinel the grades and digits are determined by the distance to that sentinel. An internal piece of length $q$ has $q<K$ and at most $O(qt B^2)$ possible grade and digit strings. A position of grade at least $d$ in the interior determines its index modulo $B^{d+1}$.
\end{lemma}
\begin{proof}
A complete gap has one head. It can reach both anchors, erase its load and test every bit. For correct positions an idle head cannot reach an error. At grade zero the zeros occur exactly at the higher grades. On deleting all grade zero sites we have the same rule at grade one, and so on. Starting at the first sentinel gives precisely the multiples of $B$ after $R$, then the multiples of $B^2$ and successively through $B^t$. At the first required multiple of $B^t$ only the last sentinel is possible. Reading backwards from the final zero proves the other assertion about a sentinel.

In any $B$ consecutive internal sites one has higher grade. Iteration forces grade at least $d$ in any $B^d$ consecutive sites, giving $q<K$. For $e=\lfloor\log_B q\rfloor$, the phases of the first $e$ projections cost at most $B^e\le q$ choices. At most $B$ sites of grade at least $e$ remain. Their phase costs $B$ choices and at most one higher site remains, with at most $tB$ choices. Equivalently these phases give a consistent index modulo $B^{e+1}$ by successive division by $B$. For any visible site of grade $\ge d$ the residue modulo $B^{d+1}$ is its value in projection $d$ times $B^d$.
\end{proof}

\subsection*{Two copies of a string}
For $1\le d<t$ use a second set of gaps at level $d$, now between successive sites of \emph{exact} grade $d$, including the two sentinels as endpoints of the outside gaps. Each site of exact grade $d$ stores a left and a right string of
\[
               a_{i,d}=a_i+\mathbf 1_{\{d=1\}} A_* w_i
\]
digits in base $\ell$. Thus a site has only two strings in total, even if it is an anchor for many position tests. Each gap compares the two strings facing into it. At a sentinel its end is free. The ordinary distances between successive exact grades are $B^d$ or $2B^d$. The two outside gaps have distances $B^d-R$ and $B^d$. In particular no two successive endpoints are adjacent in the required pattern. Ban adjacency for this second test.

Give each gap its own sliding head with the same role rules. From idle it can load a digit and its index at a real end, unload by reversal, and test agreement as before. A loaded digit has no test or change at a free end. The head can always return to the real end.

There is a further move from idle. At the left end add one to a chosen digit modulo $\ell$ and enter a pending state carrying its index. At the right end the move from idle subtracts one and enters that same pending state. Each has its inverse. At a free end change only the state. There are no other changes of state. In particular reading and pending states are disjoint. All the moves are positive.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=.86cm,y=.74cm,>=Stealth,font=\small]
\foreach \y/\v/\z/\x in {3/x/x/2,1.5/{x+1}/x/5,0/{x+1}/{x+1}/8}{
\draw[sea,line width=.8pt](1,\y)--(9,\y);
\foreach \j/\k in {0.5/\v,9.5/\z}{
\draw[draw=ink,fill=ink!5](\j-.74,\y-.4)rectangle(\j+.74,\y+.4);
\node at(\j,\y){$\k$};}
\draw[fill=white,draw=sea] (\x,\y)circle(.32);
}
\node at (2,3){$I$};\node at (5,1.5){$k$};\node at (8,0){$I$};
\draw[copper,densely dashed,thick](6.5,-.62)--(6.5,3.68);
\node[copper,above] at(6.5,3.65){cut};
\node[right,ink] at (10.65,3){idle};
\node[right,ink] at (10.65,1.5){pending};
\node[right,ink] at (10.65,0){idle};
\end{tikzpicture}
\caption{The $k$th digit at two consecutive sites of exact grade $d$. A trip from left to right changes both copies. On a prefix, the digit at the left minus the indicator of a pending change at $k$ is conserved. The tests below use the stronger fact that inserting a different idle copy gives zero.}
\label{figure}
\end{figure}

\begin{lemma}\label{strings}
For a fixed visible position pattern, all complete gaps normalize independently. A gap with both real ends and an idle head survives its own tests exactly when the strings agree. Any common value can then be changed to any other. In a truncated interval the cost of the two families of heads, up to moves, is at most $\exp(O(w_i))$ besides one free string for each real end facing a missing endpoint.
\end{lemma}
\begin{proof}
Slide a reading head to a real end and unload, or obtain a ban. Undo a pending change at either end. For two real ends an idle mismatch is now detected by carrying a differing digit. Conversely from idle equality, in a pending state the left string exceeds the right by the indicated unit vector. A reading head always carries the true common digit. No error can be reached. The two-step change of Figure~\ref{figure} gives arbitrary equal strings and works at a free end as well. The empty string uses only idle states. A real end always exists on a complete gap by the forced positions.

For each test there are at most two incomplete gaps. On each, the roles are constant or there is one head, which can slide to a fixed visible extreme. Its state has $O(1+w_i)$ choices. Raised to $O(t_i)$ this costs $\exp(O(w_i))$. No test changes another one's fields.
\end{proof}

\section{The finite presentation}\label{machine}
We give the implementation to specify the effects of inverse steps, truncated configurations and arbitrary starting tapes. All levels are finite tables. Only the table at level zero supplies generators and relations. We can also ban every pair at a level where a specified machine has halted within $t_i$ steps.

\subsection*{Tiles and signs}
Use the size rules of \cite[Section 2]{Nil}. A tile covers one, two or three blocks. At its unique main head record the size $a$ and the block index $j$ from the left, writing $H^a_j$. Before the head record $L_j$ with the block index from the left, and after it record $R_k$ with the index from the right. Indices are between one and three and a head has $1\le j\le a$. Within a block allow
\[
 L_j L_j,\quad L_j H^a_j,\quad H^a_j R_{a-j+1},\quad R_k R_k .
\]
At a seam $S\mid C(1)$ allow
\[
\begin{split}
 &\{R_1,H^a_a\}\mid\{L_1,H^b_1\},\\
 &L_j\mid L_{j+1},\quad L_j\mid H^a_{j+1},\quad
 H^a_j\mid R_{a-j},\quad R_k\mid R_{k-1}
\end{split}
\]
with valid indices. Forbid $L_3$ at a stop and $R_3$ at $C(1)$. A cut is $C(1)$ with $L_1$ or $H^a_1$. Between consecutive cuts, including just the first, the left indices force a head by the third block and the right indices then decrease to one. A piece without cuts meets at most eight blocks by the same count starting at any role.

Heads of size one or two slide freely with the stated role changes, including across an internal seam. Size one may edit auxiliary bits at its current window site, leaving data and read-only fields fixed. At the seam use
\begin{align*}
 H^1_1\mid H^1_1 &\longleftrightarrow H^2_1\mid R_1,\\
 H^2_2\mid H^1_1 &\longleftrightarrow H^3_{2,\rm start}\mid R_1,\\
 H^3_{2,\rm exit}\mid R_1 &\longleftrightarrow H^2_2\mid H^1_1 .
\end{align*}
Only the displayed roles and control change. In each join the unchanged left and right indices already count from the correct ends. These moves have positive sign.

In a palette put marks $I,U_x,V_x$ with $1\le x\le t$, allowing
\[
           II,\qquad U_xU_x,\qquad U_xV_x,\qquad V_x I.
\]
Ban a terminal $U_x$, a $U_x$ of colour $x$, a terminal $V_x$ of colour different from $x$ and adjacent equal colours. At the first site use $I\leftrightarrow V_x$ against the preceding sentinel. Use $V_x I\leftrightarrow U_x V_x$ if the left colour differs from $x$. Both signs are positive. Exchange consecutive colours with sign $-1$ when their marks are identical $I$ or identical $U_x$ and the main roles are identical nonhead roles.

A live palette fragment has length at most $3t+2$. Removing its two possible heads leaves at most three runs on which repetitions can be brought together. In a full palette with its two neighbours present, move the main head out, following its direction of travel if it is computing. The passes specified below traverse a palette without turning. Undo the check by moving $V_x$ back through its prefix. A repetition can be brought together and any missing $x$ detected by a new check. Thus all colours occur once. Conversely on a permutation the checked prefix avoids $x$ throughout any legal moves. Those moves cannot give a ban. Sorting contributes the permutation sign. These assertions concern a visible full palette even in a truncated tile.

\subsection*{The controller}
On three blocks the head has a finite state. Its directed steps have a unique destination, rejection (a ban) or exit at the second stop, even starting in an arbitrary state on an arbitrary tape. Its proper start there has the following specification.
\begin{enumerate}
\item Reject an invalid data code for a next-level letter or a banned consecutive pair among the three codes.
\item Read from auxiliary bits a proposed pair, replacement and sign. If it is a next-level equation in either direction, apply it with that sign. The third code is unchanged. Otherwise leave the codes fixed with positive sign. Test the equation independently of bans on its output.
\end{enumerate}
Only the elementary steps, with both orientations, are relations. A single success transition carries the sign. The window has a fixed number of binary tracks. Proposals, work and selector bits are auxiliary. The other tracks are current data and prescribed constants, including the program, the parameters and level. A code has unique padding. Outside the window the head carries only its finite state.

Here are implementation details of the interpreter of \cite[Section 3]{Nil} with these position tests. The head travels in monotone passes over the three blocks, treating the windows as one tape. It skips the whole long interval and palette without inspecting their mutable fields. Across an internal site in this interval it simply transfers the head, retaining direction and state. Any control not used for such travel there rejects. A stationary change uses a neighbour inside the tile, to the right except at the final stop. Initialization travels to the start, clears work, writes a $w$-bit all-ones clock and starts a fixed one-tape interpreter. Each outward pass of a round subtracts one with borrow, rejecting on underflow. The return completes a simulated step. A marked symbol carries the simulated state. On the outward pass retain two old symbols and write the update of the preceding site on a temporary track at the current one, using the local three-symbol transition rule. Carry the last update at reversal, and shift the delayed updates back during the return. Count marks up to two and reject malformed tapes or out-of-range motion. Neither the simulation nor its tape controls the borrow or can return the head to initialization. Initial, commit and exit stages have an acyclic order with monotone travel to designated sites. Reject undefined cases, including misplaced starts or exits. Thus even from a partial pass all subsequent complete rounds reduce the clock or terminate. From inside a long interval a live head can in particular be advanced to its visible edge without a choice of turn.

For uniformity, test a single next-level letter or pair as follows. Reconstruct the parameters at $t'=Dt$ and compute its widths. Check the type, fields, bounds, fixed bits and the displayed adjacency and endpoint tests. The coordinate at an internal site is just its grade and digit. To test a proposed move compare unchanged fields and check one of the listed local rules, including one physical step of the fixed interpreter. This last test never runs the proposed simulated program. First define the tests for an arbitrary header program string, then take that string to implement the two instructions above passing the same string as header data. This makes a finite specification without a recursive evaluation of the next computation.

There are $O(t')$ comparison roles and indices of $O(\log w')$ bits each, at most two strings and one position digit. All of this takes $O(w')$ bits. No calculation forms $K'$ in full. Even the sentinel test uses only $R'$ and zero. The fixed number of linear arrays for the three codes, comparisons and arithmetic requires $O_D(w)$ cells, with constants depending on the prescribed storage bounds. Testing a halt takes $t'$ simulated steps. Only binary endpoints of the next window enter these tests. Choose the hardware first, then $D$ as in Section~\ref{weights}, then the storage multiplier and $C_0$ large enough, reserving $w$ bits for each fixed parameter including $C_0$. Finally take $t_0$ large enough for the fixed strings, the bound on $R$ and the polynomial round bound to fit the clock at every level. Explicit bounds for the finite loops make the choices effective. In particular the possibilities at each of $C(1),C(2)$ are bounded by an absolute hardware constant. No comparison role occurs there.

\subsection*{Projection}
In a ready block all independent heads are idle at a fixed extreme of their gaps, strings and auxiliary fields are zero, the palette is sorted with idle marks, and the main head has size one at $C(1)$. Write $\widehat v$ for the word of ready blocks with successive data $v$. Write $A^{(i)}$ for the algebra at level $i$.

\begin{lemma}\label{lift}
In the absence of halt bans, independent parent classes lift to independent ready classes at every length. For $m\ge3$ the rule $[v]\mapsto[\widehat v]$ gives an injection
\[
                A^{(i+1)}_m\longrightarrow A^{(i)}_{mK_i}.
\]
In a live concatenation of complete tiles covering at least three blocks, normalization gives a live parent word with one letter per block. Its output and sign are computed separately on each tile, and separately on the halves of a double tile.
\end{lemma}
\begin{proof}
Finish computations and split into single blocks. Normalize the independent tracks by Lemmas~\ref{ruler} and \ref{strings}, clear auxiliaries and sort palettes. Invalid data can be detected on a triple containing the block. Any parent ban can likewise be tested. For a parent relation on a ban-free input, set the proposal bits before joining, run the triple and split. This also implements a relation with banned output. If only the input has a ban use the reverse orientation, and if both have bans both lifts already vanish. This proves well-definedness and the normalization assertion. In a double tile only the two independent palette signs occur and each half keeps its own data.

For independence take any linear functional $f$ on the parent degree. Give a lower word value zero unless it tiles completely, has correct positions, valid independent checks, permutation palettes and valid colour marks. For a reading head require the correct load, and for a pending head require the indicated difference when both ends are real. These conditions on whole intervals are preserved in both directions. Run the triples separately, assigning zero on rejection or invalid final codes. Otherwise assign
\[
      \left(\prod \text{computation signs}\right)
      \left(\prod \text{permutation signs}\right) f([v])
\]
for the resulting codes $v$. A directed step has the same destination as its successor, with the extra step sign. At a start the original codes and the result agree in the parent up to sign, or the input already vanishes. This uses $f$ on the whole word, including any ban created beyond the triple. At an exit the codes are unchanged. A colour exchange contributes its sign, and the other moves preserve the value. The role rules preserve complete tiling in both directions. Thus bans have value zero and the functional descends. On ready words it restricts to $f$, also for $m=1,2$, where there is no triple.
\end{proof}

Lifting a letter from arbitrarily high levels gives infinite dimension. If the halt ban ever fires, that level has bounded length. At the preceding level a sufficiently long word contains arbitrarily many blocks in whole tiles. The forward part of the proof, which tests bans as well as equations, propagates bounded length downwards.

\section{Cancellation for all matrices}\label{weights}
\begin{proposition}\label{nil}
All matrices over the positive algebra are nilpotent individually, also after commutative scalar extension.
\end{proposition}
\begin{proof}
Use the sum from \cite[Section 5]{Products}. Give labels $u$ of lengths one or three arbitrary $d$ by $d$ matrix weights over a commutative algebra. Let $O_i(d)$ stand for eventual vanishing, uniformly in these weights, of
\[
      \sum_{|u_1\cdots u_r|=n} M(u_1)\cdots M(u_r)\otimes [u_1\cdots u_r].
\]
If $t_i\ge 100(d^2+1)$ a long live word has a freely interchangeable palette run of length at least $t_i/10$. Choose the first maximal such run from the non-colour fields. More than $d^2$ whole labels lie inside it. Permuting these labels acts freely because the colours are different, and preserves the selected run. A transposition has sign $-1$ since both lengths are odd. The alternating matrix product vanishes by expansion in matrix units, pairing two equal units. This works in characteristic two as well.

We claim $O_{i+1}(Cd)\Rightarrow O_i(d)$ with an absolute hardware constant $C$. Fix the two end words before the first cut and from the last cut onwards. Each has length at most $20K_i$ by the bound on palette fragments and the cut rules. Sum over raw tiles between them. The number $m$ of blocks in these tiles is fixed by the length and tends to infinity. A label started in one piece can leave at most two letters to read at the next seam, which are at $C(1),C(2)$. The state is free or specifies these letters. In particular its size is independent of the number of colours and of the strings.

For each piece use a matrix indexed by incoming and outgoing states with $d$ by $d$ entries. Consume a prescribed incoming suffix with identity weight, checking every letter. Factor the remaining part, charging each weight in full at its first letter and allowing a final overhang as specified by the outgoing state. Include the end pieces with free outside states, disallowing any unmatched suffix at the final end. Multiplication sums each original factorization once. All internal pieces have length at least three.

Keep the whole tiles with valid independent checks, permutation palettes and successful normalization to valid output codes. Every omitted term is zero in context by the forward argument. Even inconsistent concatenations with the fixed ends can be included since they equal their normalized products in context. Assign the matrix of each retained piece times its normalization sign to the parent label of length one or three. For a double tile split at its internal seam, adding two waiting states according to the half containing the head. The first half goes from free to the specified waiting state and the second returns to free. The matching halves concatenate freely, with separate data and signs by Lemma~\ref{lift}. Sum the matrices for equal parent labels. The free-to-free component in these extra states of the degree-$m$ parent sum, lifted linearly and multiplied by the end words and their matrices, is the required contribution. Indeed the cut rule uniquely recovers all these tiles from a live raw word. Taking the product of the two finite state sets gives $C$.

Fix $D>C^2$. Then $t_i/(C^i d)^2$ tends to infinity, which proves $O_0(d)$ for every $d$. For a matrix $X=\sum M_v\otimes[v]$ use one path per nonempty word $v$ from a common vertex back to itself with disjoint internal vertices. Weight its first edge by $zM_v$ for a central variable $z$ and the others by the identity. Use the resulting block adjacency matrices on single letters. In the common return block the coefficient of $z^k$ is the degree-$n$ part of $X^k$. It vanishes for all large $n$ uniformly in $k$ and for $n<k$. This proves the proposition.
\end{proof}

\section{Counting the two ends}\label{count}
Interpolate a function $F$ by $F(1)=0$ and
\begin{equation}\label{profile}
 F(n)=\sum_{j<i}\lambda_j\log K_j+\lambda_i\log(n/P_i)
                 \qquad(P_i\le n<P_{i+1}).
\end{equation}
Thus $F$ is nondecreasing and Lipschitz in $\log n$. In the rest of the proof the constants in error terms may depend on the fixed parameters. In lower bounds we isolate losses independent of $A_*$.

\begin{proposition}\label{upper}
For every $n$ sufficiently large,
\[
                   \log h(n)\le \log n+2F(n)+O(u(n))
\]
whenever that degree survives.
\end{proposition}
\begin{proof}
At length $m>100K_i$ remove the ends as in the matrix argument. If $m'$ is the number of intervening blocks, $m/K_i-40\le m'\le m/K_i$. The length of the first end and $m'$ determine the other length. This costs $O(K_i)$ choices in all. Both ends are attached to a known cut. For fixed lengths their position patterns have $\exp(O(w_i))$ choices. Indeed each contains a bounded number of blocks. Specify the visible types and lengths outside the long intervals, costing $O(\log(W+t))$ bits per block. Any long interval seen from a cut has a visible sentinel, and its visible length is determined after these choices since all complete intervals have fixed length.

Window contents and palette fields cost $O(W+t\log t)=O(w_i)$ bits per block. A main head in a long interval can be moved to a visible edge or yields a ban, by monotone travel. Thus even in an incomplete tile it costs $O(w_i)$ bits up to moves. All independent gaps except those cut at the outermost ends normalize. By Lemma~\ref{strings} the remaining cost, beyond $\exp(O(w_i))$, is at most one string per grade per end. These fragment moves use only visible sites. Projection on the middle now gives
\[
 h_i(m)\le K_i\exp(2\lambda_i\log K_i+O(w_i))
                  \max_{m'} h_{i+1}(m'),
\]
where $h_i$ denotes the degree dimensions at level $i$. This counts spanning classes. It does not count arbitrary head positions as distinct words in a normal form.

If $m\le100K_i$, a piece wholly internal to a long interval has at most $m\exp(O(w_i))$ position patterns by Lemma~\ref{ruler}. Otherwise record one visible type boundary at cost $O(m)$, or the initial window address if necessary. All long pieces then have a sentinel, and only boundedly many blocks are met. The same count applies. At either exposed end there is at most one facing string per grade. For $m<K_i$ put $e=\lfloor\log_{B_i}m\rfloor$. In the partial long interval at that end there is at most one internal position of grade $>e$ by the projection rule. The real endpoints for those grades therefore cost at most one further pair of strings. The lower grades cost at most $2e a_i$ digits and the bonus costs $O(w_i)$. This proves
\[
                   h_i(m)\le m\exp(2\lambda_i\log m+O(w_i)).
\]
For $m\ge K_i$ the same inequality follows by counting all grades. Stop at the first such short scale $i$. The terminal length is at most $n/P_i$ and $P_i\le n$. If $n/P_i>K_i$ then $n/P_i\le 100K_i+80$ by summing the discarded ends backwards. Hence the total charge for strings is at most $2F(n)+O(1)$, and \eqref{scale} absorbs the remaining errors.
\end{proof}

\section{Reading a position and testing a product}\label{products}
A phase of modulus $m$ and threshold $N$ assigns to each live word of length at least $N$ a starting coordinate modulo $m$, constant on its component. A subword above the threshold at offset $b$ has coordinate larger by $b$.

\begin{lemma}\label{phase}
There are phases of modulus $P_i$ with threshold $O(P_i)$. For $1\le e\le t_i$ and $m\mid B_i^e$ there is a phase of modulus $P_i m$ with threshold
\[
                        O(P_i(B_i^{e-1}+t_i+1)).
\]
The constants can be taken absolute for sufficiently large $t_0$.
\end{lemma}
\begin{proof}
At level $i$ a visible window address, sentinel or stop determines the block coordinate. In the long interval one subtracts $R$ from the index and adds $W$, with positions counted from zero. A site of grade at least $e-1$ there determines the coordinate modulo $B_i^e$ by Lemma~\ref{ruler}. These readings agree wherever visible, by the successive projections, the prescribed positions at the two sentinels, and the length of any palette visible between its two neighbours. Passing a seam adds a multiple of $K_i$. An interval of length $10(B_i^{e-1}+t_i+1)$ has a reading since a palette fragment has length at most $3t_i+2$. Subtract its offset and reduce modulo $m$. For $m=1$ start with threshold one.

Descend one level at a time, using the first and last cuts. If $b$ sites precede the first cut at level $j$ and $v$ is the normalized parent word between the cuts, set $\sigma_j=K_j\sigma_{j+1}(v)-b$, multiplying the modulus by $K_j$. An input threshold $N'$ becomes $K_j(N'+100)$. Restriction retains a consecutive sequence of complete tiles with the very same outputs, since cuts are read on single sites. This proves the subword rule. The threshold at level zero is bounded by $P_i$ times the starting threshold plus $200P_i$. Double it and add two, so that across any pair move an unchanged prefix or suffix has the earlier threshold length. The subword rule gives invariance. This is the descent in \cite[Section 2]{Prime}, here applied inside a block.
\end{proof}

The next statement quantifies a distinction between choosing a position for a cut and choosing a string across it. We use a parameter $b>0$ for the desired surplus in the lower bound. We may take $A_*$ large depending on $b$, the bound on the $\lambda_i$ and $D$, and then enlarge the window and the initial scale as required.

\begin{theorem}\label{splice}
Fix a live word of length $N$ sufficiently large and class $z$. There is a representative up to sign and a set of good cuts in the middle half omitting fewer than $N/1000$ of the integer cuts there. At each good cut one may vary independently a tuple with at least
\[
                         \exp(F(N)+b u(N))
\]
values, preserving the class. Taking opposite sides with different values gives zero. Two good cuts separated by at least $N/6$ may be used simultaneously, with independent tuples. In particular there are nonempty words $l_\alpha,v_\alpha,r_\alpha$ such that
\begin{equation}\label{delta}
 [l_\alpha v_\beta r_\alpha]=\delta_{\alpha\beta} z,\qquad
 \#\{\alpha\}\ \ge N^2\exp(2F(N)+b u(N)),
\end{equation}
where one common sign is allowed on the right.
\end{theorem}
\begin{proof}
Choose the largest $i$ with $P_i\le N/L$, for an absolute constant $L$ sufficiently large, say $10^8$. Write $q=N/P_i$, so $L\le q<L K_i$. At successive levels $j<i$ normalize between the first and last cuts and pass to the parent, saving the two end words. The visible interval at level $j$ has length between $N/P_j-80$ and $N/P_j$. The total loss at either end up to level $j$ is at most $40P_j$ in original units, by geometric summation. All intermediate transfers involve at least three blocks. Lift back using ready blocks. Thus the same central region is tiled by encoded letters at each level $j\le i$, each occupying $P_j$ original sites. At the top, on complete visible gaps of the second tests put heads in a fixed idle position and strings zero. All these changes preserve the class up to sign. Lower ready blocks already have that form.

At levels $j<i$ use all grades $1\le d<t_j$. At level $i$ use grades one through
\[
                   e=\lfloor\log_{B_i}(q/L)\rfloor<t_i .
\]
For a cut to be good, at each used level it must be strictly inside a long interval, with real endpoints available on both sides for every used grade. Require that the two facing sites be wholly on their respective sides in original units. Require also that all these gaps lie within distance $N/100$ of the cut.

Here are explicit estimates for these exclusions. In level-$j$ units write $Q=N/P_j$ and $U=B_j^{t_j-1}$ below the top, $U=B_i^e$ at the top. Ignore a level with no used grades. Discard the sites outside long intervals and a margin $4U+10$ at each end of each such interval, including any truncated end. There are at most $Q/K_j+3$ intervals, since all intervening full blocks have length $K_j$. The discarded proportion is at most
\[
          (1/K_j+3/Q)(2W_j+10t_j+10U+50).
\]
Indeed successive exact grades are at distance at most $2U$, also in a floating piece by the position projections. The margin makes both endpoints real and the displayed distances are less than $N/100$ in original units. For $j<i$ one has $Q\ge L K_j$, so these losses are $O(1/B_j)$ per level. At the top $Q\ge LU$ and $U\ge B_i$ if used. In addition discard cuts meeting a site of a used grade or one of its immediate neighbours. By the grade-one projection this costs at most $6/B_j+12/Q$ per level after the margins are discarded. Counting whole encoded letters in these estimates covers even cuts inside an encoding. The sum is less than $1/1000$ for large $t_0$. These bounds also apply at a seam between two upper blocks.

At a good cut take, for each used grade, the gap straddling it. Change the two facing strings to any equal value and restore the idle head. This is possible by Lemma~\ref{strings}. Two distant cuts use disjoint gaps. Perform changes first at the highest level and then while lifting back at the remaining levels. The lower position patterns and gap fields in a ready encoding are independent of the encoded letter. Hence every choice is available. The log of the number of choices at one cut is at least
\[
 \sum_{j<i}(t_j-1)a_j\log\ell+ e a_i\log\ell
                         + A_* w_{i-1}\log\ell .
\]
Without the last term this is at least $F(N)-O(w_i)$. The loss is at most one missing grade and $t_j$ roundings at each lower level, and one digit scale plus the constant $\log L$ at the top. If $q>K_i$, the excess argument is at most a factor $L$. The constants in this loss are independent of $A_*$. Since $w_{i-1}\asymp w_i\asymp u(N)$, the last term can pay any fixed multiple of $u(N)$.

We verify the zero test carefully. At equal physical cuts a splice with different tuples has an earliest differing level, counting from level zero upwards. Below it, the selected pairs have matching strings and can be normalized back to zero with the idle heads restored. In each lower ready expansion a changed upper site is wholly on one side of the cut, by the neighbourhood exclusion. All other upper letters crossing the cut have identical encodings after these normalizations. Thus the central tiled word is the ready expansion of the spliced upper word. The saved end words were never changed. Repeat up to the differing level. There the two real ends have unequal strings with idle head, which gives zero. Lemma~\ref{lift} carries zero down in the complete middle intervals, and multiplication by the saved ends preserves it. The same argument works for two cuts since the changes at one miss the other. Equal tuples restore the one common class.

Finally put $M=P_i B_i^e$, so $N/(LB_i)<M\le N/L$. By Lemma~\ref{phase} it is readable on pieces of length $N/10$, using the trivial top phase when $e=0$. The threshold bounds in its proof suffice since $q\ge L$ and $q\ge LB_i^e$ when $e>0$. In each of $[N/4,3N/10]$ and $[7N/10,3N/4]$ choose a subinterval of length at most $M/2$ containing $\Omega(M)$ good cuts, by averaging. Every variant of the whole word has the same phase. A live insertion of another middle must therefore have its first cut congruent to the receiving first cut modulo $M$, by reading prefix and middle. Reading middle and suffix gives the second congruence. These force equality of both cuts. The preceding test now distinguishes the tuples independently. The cost $2\log(N/M)=O(w_i)$ is absorbed by increasing $A_*$ at the outset. This proves \eqref{delta}.
\end{proof}

\begin{corollary}\label{each}
For an infinite realization and any requested surplus $b$, with storage as in Theorem~\ref{splice},
\[
      \log h(n)=\log n+2F(n)+O(u(n)),\qquad
      \log H(n)=2\log n+2F(n)+O(u(n)).
\]
The two errors can both be made at least $b u(n)$ for all large $n$.
\end{corollary}
\begin{proof}
Apply the proof of Theorem~\ref{splice} at $N=4n$, requiring cuts $a,a+n$. For $a$ between $N/4$ and $N/3$ there are $\Omega(N)$ choices good at both ends. Restrict again to one interval of length $M/2$ with $\Omega(M)$ choices. All inserted middles now have length $n$, and the two-sided test gives linear independence by multiplying a proposed relation by each pair of ends. Absorb the same phase loss. Proposition~\ref{upper} gives the reverse estimate. Sum over the last half of the degrees for the lower estimate on $H$, using the bounded slopes of $F$ and increasing the initial surplus if necessary. For the upper estimate use monotonicity of $F$.
\end{proof}

\begin{theorem}\label{quotient}
In every infinite realization just constructed, each
infinite-dimensional algebra quotient has both growth estimates
of Corollary~\ref{each} with the same surplus. Use the filtration
$V_n$ spanned by the images of positive words of length at most
$n$, with $h(n)=\dim V_n/V_{n-1}$ and $H(n)=1+\dim V_n$.
The estimates are uniform over the quotients, including
inhomogeneous ones. In particular the same exponents occur in a
prime just infinite quotient, and in a prime graded just infinite
quotient if the grading is required.
\end{theorem}
\begin{proof}
The associated graded algebra is a graded quotient of the original.
If any positive degree vanished, generation in degree one would
force finite dimension. At $N=4n$ choose a word surviving in its
associated graded degree. Run the proof of Corollary~\ref{each}
on this word. All the splicing identities survive, with the same
nonzero diagonal value in the quotient. Thus all the indicated
degree-$n$ middle words remain independent even modulo shorter
words. The upper bound holds by surjection. This extends the
fixed-output comparison in \cite{Products} by choosing the output
after passing to the quotient.

Choose a maximal ideal among those of infinite codimension,
or among the homogeneous ones of infinite codimension for the
graded version. A chain cannot first acquire finite codimension
at its union. A finite spanning word list, expressions for the
generators and a multiplication table by generators would
already witness it at one stage. In the resulting quotient every
nonzero ideal of the indicated kind contains a power of the algebra,
since finite-dimensional nil algebras are nilpotent. No such
power is zero. This proves primeness in the first case and
graded primeness in the second. For ordinary primeness in the
second case, the highest homogeneous parts of each nonzero
ideal span a nonzero graded ideal. A zero product would give
a zero product of these graded ideals. No finite presentation
is asserted for these further quotients.
\end{proof}

\begin{theorem}\label{almost}
For bounded slopes and any prescribed $b>0$, the storage may be
chosen so that the following holds. Put
$\eta_N=\exp(-(\log N)^{1/6})$. For each nonzero functional on
$A_N$, all but at most $\eta_N N$ cuts are good, for all large
$N$. For any $k\ge1$ of these good cuts separated pairwise by
at least $\eta_N N$ sites, group the resulting $k+1$ consecutive
pieces alternately on the two sides of a matrix flattening of the
functional in the word basis. Its rank is at least
\[
                    \exp\big(k(F(N)+b u(N))\big).
\]
The good set may depend on the functional.
\end{theorem}
\begin{proof}
Choose a word with nonzero value. In the proof of
Theorem~\ref{splice} replace $L$ by $L_N=\eta_N^{-3}$ and
use the indicated largest $i$ for that choice. Then
$\log(N/L_N)\sim\log N$, so $w_i\asymp u(N)$ as before.
Omit all levels below $r=\lfloor 2i/5\rfloor$ from the
string choices. The loss from their ordinary digits is
$O(\log P_r)=o(w_i)$ since $t_j=t_0D^j$ and
$\log P_r=O(t_r^2\log t_r)$. The extra loss at the top is
$O(1+\log L_N)=o(w_i)$. The bonus at level $i-1$ is still
present, so the same choice of a sufficiently large $A_*$
gives the stated number of choices per cut.

Use the whole visible interval at each level, discarding both
saved ends and the margins in that proof. The saved ends cost
$O(P_i/N)=O(1/L_N)$ in proportion. The remaining exclusions cost
\[
           O\left(\sum_{j=r}^i B_j^{-1}+L_N^{-1}\right)
                  =o(\eta_N),
\]
since $w_r\gg (\log N)^{1/6}$ with ratio tending to infinity,
by $\log N=O(t_i^2\log t_i)$. All changed sites, including
their entire lower encodings, lie within $O(N/L_N)$ of the
chosen cut: below the top $U P_j\le P_{j+1}$ and at the top
$U P_i\le N/L_N$ whenever a grade is used. Thus the altered
neighbourhoods are disjoint, even for a growing number of cuts.

Take every combination of the tuples, and index rows and columns
by the alternating pieces of the corresponding word. At each
cut the two facing strings now come from opposite indices. If
the indices differ, normalize up to the first differing level
as in the splice proof. At least one gap detects unequal strings,
so the mixed word vanishes. Equal indices give the same nonzero
value up to a common sign. This is a diagonal submatrix of the
required order.
\end{proof}

\section{Proofs of the spectrum and the rank bound}
\begin{proof}[Proof of Theorem~\ref{main}]
For bounded $\lambda_i$, Corollary~\ref{each} expresses both pairs in terms of the lower and upper limits of $F(n)/\log n$. This ratio is an average of successive slopes with weights $\log K_j$ and a possible last partial weight. To realize the prescribed pair, make the slopes run through $(s_j-2)/2$ in order, holding the $j$th value for at least $j$ consecutive levels. To meet the resource bound, use a fixed machine producing the sequence, with a separate current output and a tape for the next one. Pause after the $j$th output for at least $j$ steps. At level $i$ run just the first $i$ steps and use the last completed value, initially zero. A fixed bound on the sequence may be supplied. The floor defining $a_i$ takes elementary arithmetic on $O(i+\log w_i)$ bits. This meets the required bounds even for arbitrarily slow computations.

The weights increase by at least $D^2$ at each step. At the end of each long constant run the contribution of all earlier slopes tends to zero. Conversely removing a fixed initial segment changes the average by $o(1)$. This proves both limits. Proposition~\ref{nil} supplies the matrix assertion.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{rate}]
Use $\lambda_i=(s-2)/2$ at every level. Corollary~\ref{each} gives the growth. With the optional halt test the alternative follows from Lemma~\ref{lift} and the paragraph after it. A zero degree certifies finite dimension, and for signed word tables that test is effective in every fixed characteristic.

Over $\C$ identify the common kernel of the translates of the orthogonal projector onto the relation space with $A_n^*$ in the word basis. The projector is rational by elimination. Given any nonzero functional choose a word on which it is nonzero. At a good cut in the middle third the single-cut assertion of Theorem~\ref{splice} gives a diagonal submatrix in the coefficient flattening, with a common nonzero diagonal and order at least $\exp(F(n)+cu(n))$. The rank of that flattening is the Schmidt rank.
\end{proof}

\begin{corollary}\label{unbounded}
Allow either endpoint to be infinite. Theorem~\ref{main} still holds for arbitrary computable rational sequences in $[2,\infty)$. In these realizations, for $P_i\le n<P_{i+1}$,
\begin{align*}
  \log h(n)&=\log n+2F(n)+O((i+1)u(n)),\\
  \log H(n)&=2\log n+2F(n)+O((i+1)u(n)).
\end{align*}
The logarithm of the number of indices in \eqref{delta} may likewise be taken at least $2\log N+2F(N)-O((i+1)u(N))$ at the scale of $N$.
\end{corollary}
\begin{proof}
At output $j$ cap the requested slope by $j$, which preserves the two extended limits. Start the first output at step one or later. Thus $0\le\lambda_i\le i+1$. Use $W=C_0(i+1)w_i$ and the same sentinel convention. A letter has $O((i+1)w_i)$ bits, since the only longer fields are the two strings at a single grade. At level $i+1$ this cost increases by a bounded factor. The tests use this space and polynomially many rounds in $t_i$, as $i=O(\log t_i)$. Neither the first two sites nor the comparison and cancellation arguments change. The count of incomplete head states still uses $O(t_i\log((i+1)w_i))=O(w_i)$ bits. The window cost, the omitted grade and the last partial scale now cost $O((i+1)w_i)$, summed by geometric growth. The estimates on discarded cuts are unchanged up to absolute constants since $W_i/B_i\to0$ uniformly upon increasing $t_0$. A constant rescaling of the argument changes $F$ by $O(i+1)$. This proves the estimates, with error $o(\log n)$. At the end of the $j$th run the older slopes contribute at most $jD^{-2j}$ to the average. The same limit argument gives the claim, including the case of lower limit infinity. Necessity uses the same computable degree sequence. The filtered quotient proof of Theorem~\ref{quotient} uses only the two-sided tests and the upper bound, so both estimates with this enlarged error persist in every infinite-dimensional quotient as well.
\end{proof}

\begin{corollary}\label{all}
For all infinite-dimensional finitely presented homogeneous associative algebras generated in degree one, the full list for $H$ is the one in Corollary~\ref{unbounded} together with $(1,1)$. The full list for $h$ is its translate by $(-1,-1)$. The same lists hold for rational nearest-neighbour open chains surviving at all lengths, using cumulative and individual zero-space dimensions respectively.
\end{corollary}
\begin{proof}
We recall the small-growth argument of Ufnarovski \cite{U}. Order words lexicographically in each degree. The normal words, chosen successively by linear independence, are closed under factors. If $h(k)\le k$, form the graph of these length-$k$ words, with edges for overlaps by $k-1$ letters. Every doubly infinite path gives a periodic word. Indeed at most $k$ length-$k$ factors occur, so the factor counts stabilize in one step by then, giving unique continuation in both directions. Thus in any finite path the part between a repeated vertex near the left and one near the right lies on a periodic path, by extending both cycles. More precisely, discard $k$ vertices on either side. Each remaining segment extends to a doubly infinite path by the repetitions in the two end lists of $k+1$ vertices. Such paths have period at most $k$. This bounds the number of possible middle words independently of the length, and the ends have bounded length. Hence $h$ is bounded and $H$ has linear growth. One free generator gives this case. Otherwise $h(k)\ge k+1$ for every $k$ and the computability argument after Theorem~\ref{rate} applies. Every other pair already has a signed quadratic realization and hence a rational orthogonal projector. Conversely the open spaces are dual to the graded pieces of the quadratic presentation.
\end{proof}

\begin{corollary}\label{decision}
Fix a rational $s\ge2$. Testing Gelfand--Kirillov dimension $s$ is $\Pi^0_3$-complete, even among infinite signed quadratic algebras with the matrix property of Theorem~\ref{main} and with lower growth exponent promised equal to $s$ and upper exponent at most $s+1$. Testing convergence of the growth exponent is equally hard on this promise. The same conclusions apply to cumulative open-chain dimensions.
\end{corollary}
\begin{proof}
Degree dimensions of signed tables are computable in fixed characteristic. On the promise, for rational approximations $z_n$ to the log ratios with error tending to zero the test is
\[
       \forall k\ge1\ \exists N\ \forall n\ge N\qquad z_n\le s+1/k .
\]
For hardness start with any predicate $\forall j\ge1\ \exists a\ \forall b\ R(e,j,a,b)$ with computable $R$. At stage $r$ in rows $1\le j\le r$ keep the least $a\le r$ passing the first $r$ tests, using $r+1$ if none passes. In a true row the choice stabilizes, and in a false row it tends to infinity. Output $s$ at every stage and also $s+1/j$ for every row whose choice changed, including its first appearance. The lower limit is $s$ and the upper limit equals $s$ exactly when every row is true. The simulator in the proof of Theorem~\ref{main} runs this enumeration for only $i$ steps at level $i$. Its bound and physical hardware are uniform in $e$, so the finite table is produced effectively. Convergence is the same test on the promise.
\end{proof}

\begin{corollary}\label{lie}
All pairs of Theorem~\ref{main} and Corollary~\ref{unbounded} occur simultaneously for cumulative and degree growth, with the same shift, for positively graded finitely presented Lie algebras in which each adjoint is nilpotent. The estimates and finiteness alternative of Theorem~\ref{rate} apply. Relations have degrees two and three.
\end{corollary}
\begin{proof}
Use the five-index Lie presentation in \cite[Theorem 12]{Nil}. Its map to the commutator Lie algebra of $\Mat_5(A)$ has central kernel and gives, for $r$ generating letters and $h(0)=0$,
\[
           20h(n)\le \dim L_n\le 20h(n)+20r h(n-1).
\]
A nilpotent matrix has nilpotent adjoint, by commuting left and right multiplication. One more bracket kills the central kernel. The estimates follow from the displayed bound and the control on $F$ under constant rescaling. In the finite case the displayed bound gives finite dimension.
\end{proof}

For the unitization, a matrix satisfies a monic polynomial modulo the positive ideal by Cayley--Hamilton, and some power of that polynomial annihilates it by Proposition~\ref{nil}. Thus even algebraicity in every matrix size is compatible with the minimum dimension. The lower bound from \cite{Linear} still leaves room below the examples at that dimension.

\begin{question}
Does an infinite-dimensional finitely presented graded nil algebra exist with $h(n)=O(n\log n)$?
\end{question}

\small
\par\medskip\noindent\textbf{Companion proofs.}
The source archive includes the cited arguments in \texttt{anc/proofs}.
The file names use the bibliography keys \texttt{Products}, \texttt{Nil}, \texttt{Linear}, \texttt{Near}, \texttt{Prime}.

\end{document}